\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit,matrix}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,
pdfstartview=FitH,linktoc=all}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\vb}{\operatorname{vb}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Lattice coverings and vector balancing]
{Lattice coverings do not characterize vector balancing}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{13 December 2026}
\hypersetup{pdftitle={Lattice coverings do not characterize vector balancing}}

\begin{document}
\begin{abstract}
The lattice parameter
$\alpha(C,K)=\sup_\Lambda\mu(\Lambda,K)/\lambda_n(\Lambda,C)$
is a classical lower bound for the full vector-balancing constant.
We show that the reverse comparison fails by an unbounded factor,
even for ellipsoidal sources and cube targets. For
$m=2^{k-1}$, an explicit ellipsoid $C_k\subset\R^m$ satisfies
$\vb(C_k,B_\infty^m)\ge\sqrt{k}$ and
$\alpha(C_k,B_\infty^m)\le C\sqrt{1+\log k}$.
The thickness of the ellipsoid is specified by an elementary formula.
Linear normalization gives the same separation for the Euclidean ball
against a centrally symmetric parallelepiped. An explicit crosspolytope
version has the standard basis as its bad signing input.

The proof identifies the exact limit of $\alpha$ when the source
collapses to a subspace: the limit is a supremum over quotient images
of the source and target. Every quotient arising from the construction
has a Hilbert right inverse through a cube. Gaussian first-chaos
projection bounds its Gaussian radius by $C\sqrt{1+\log k}$.
An elementary Gaussian-noise argument gives a second proof of an
unbounded separation without the logarithmic $K$-convexity estimate.
\end{abstract}
\maketitle
{\small\tableofcontents}

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}
>{\raggedright\arraybackslash}X
>{\raggedright\arraybackslash}p{.20\textwidth}@{}}
\toprule
Input or hypotheses & Conclusion & Statement and proof\\
\midrule
Explicit ellipsoid in dimension $m=2^{k-1}$
& $\vb\ge\sqrt{k}$ while $\alpha\le C\sqrt{1+\log k}$
& Theorem~\ref{main:separation}, \proofref{proof:separation}\\
Euclidean-ball or crosspolytope source
& The same unbounded gap against parallelepipeds
& Corollaries~\ref{cor:euclidean} and~\ref{cor:crosspolytope}\\
Symmetric bodies $C_\epsilon\to C_0\subset E$
& Exact limit of $\alpha$ through all quotients with $\pi E=\R^r$
& Theorem~\ref{thm:degeneration}, \proofref{proof:degeneration}\\
$Z=WB_\infty^N$, $WV=I_r$, $\|V\|_{2\to\infty}\le1$
& $(\E\|g\|_Z^2)^{1/2}\le C\sqrt{1+\log r}$
& Theorem~\ref{thm:gaussian-quotient}, \proofref{proof:gaussian-quotient}\\
Any rank-$k$ matrix $U$ with unit-bounded rows
& Uniform explicit thickness for the quotient covering bound
& Proposition~\ref{prop:thickness}, \proofref{proof:thickness}\\
Any $r$-dimensional normed space
& Elementary bound $K_G\le2r^{1/6}$ and a second separation proof
& Proposition~\ref{prop:elementary-chaos}\\
\bottomrule
\end{tabularx}
\end{center}

\section{The comparison and the counterexample}\label{sec:introduction}

Let $C,K$ be origin-symmetric convex bodies with nonempty interior
in $\R^n$. Their full vector-balancing constant is
\begin{equation}\label{eq:vb}
 \vb(C,K)=
 \sup_{N\ge1}\ \sup_{v_1,\ldots,v_N\in C}\
 \min_{\varepsilon\in\{-1,1\}^N}
       \left\|\sum_{i=1}^N\varepsilon_i v_i\right\|_K.
\end{equation}
Here $\|\cdot\|_K$ is the gauge of $K$. For a full-rank lattice
$\Lambda\subset\R^n$, let $\mu(\Lambda,K)$ be its covering radius
in this norm, and let $\lambda_n(\Lambda,C)$ be the least $t$
for which $\Lambda\cap tC$ contains $n$ independent vectors.
The lattice parameter of Banaszczyk and Szarek~\cite{BS97} is
\begin{equation}\label{eq:alpha}
 \alpha(C,K)=\sup_\Lambda
      \frac{\mu(\Lambda,K)}{\lambda_n(\Lambda,C)}
 =\sup_{\lambda_n(\Lambda,C)\le1}\mu(\Lambda,K).
\end{equation}
Both quantities are invariant under a common invertible linear
change of coordinates.

Write $\beta_n(C,K)$ for the version of \eqref{eq:vb} with exactly
$n$ columns; zero columns are allowed. The classical comparisons are
\begin{equation}\label{eq:classical}
 \alpha(C,K)\le\beta_n(C,K)\le\vb(C,K)\le2\beta_n(C,K).
\end{equation}
The first comparison follows by replacing an admissible lattice
by a sublattice generated by $n$ vectors in $C$, then rounding
its fundamental parallelepiped by the dyadic discrepancy argument.
For completeness, if $A$ has those columns, every subcollection
has discrepancy at most $\beta_n(C,K)$. Successively rounding
binary digits of $x\in[0,1]^n$ gives $z\in\{0,1\}^n$ with
$\|A(x-z)\|_K\le\sum_{j\ge1}2^{-j}\beta_n(C,K)=\beta_n(C,K)$.
For the last comparison, float a coefficient vector in the
kernel of an arbitrary input until at most $n$ coordinates remain
fractional, and apply the sign version of the same rounding
argument. These comparisons are also recorded
in~\cite{Szusterman}.

Whether a dimension-free reverse to the first comparison holds
for symmetric targets is a natural question. The Euclidean-source
version is explicitly discussed in~\cite[p.~2]{Szusterman}.
Our construction disproves the dimension-free comparison in that
restricted setting.

\begin{maintheorem}[Explicit separation]\label{main:separation}
There is an absolute constant $A_0$ with the following property.
Let $k\ge3$, put $m=2^{k-1}$, and index the rows of
$U:\R^k\to\R^m$ by
\[
 \mathcal S_k=\{\sigma\in\{-1,1\}^k:\sigma_1=1\},
 \qquad U_{\sigma i}=\frac{\sigma_i}{\sqrt{k}}.
\]
Define
\begin{equation}\label{eq:specified-thickness}
 T_m=4m^2,\qquad
 B_m=8m^3T_m^m,\qquad
 e_m=B_m^{-(m+2)}.
\end{equation}
For every $0<e\le e_m$, the ellipsoid
\begin{equation}\label{eq:ellipsoid}
 C_e=(UU^\top+e^2I_m)^{1/2}B_2^m
\end{equation}
satisfies
\begin{equation}\label{eq:main-gap}
 \vb(C_e,B_\infty^m)\ge\sqrt{k},
 \qquad
 \alpha(C_e,B_\infty^m)\le A_0\sqrt{1+\log k}.
\end{equation}
The first inequality is witnessed by the $k$ columns of $U$.
\end{maintheorem}

The ratio in \eqref{eq:main-gap} is at least
$c\sqrt{\log m/(1+\log\log m)}$. In particular, its divergence
occurs for a completely specified family of positive definite
ellipsoids. No limiting body is used as the counterexample.

\begin{corollary}[Euclidean source]\label{cor:euclidean}
There are centrally symmetric parallelepipeds $P_k\subset\R^{2^{k-1}}$
such that
\[
 \vb(B_2^{2^{k-1}},P_k)\ge\sqrt{k},
 \qquad
 \alpha(B_2^{2^{k-1}},P_k)\le A_0\sqrt{1+\log k}.
\]
One may take
$P_k=(UU^\top+e_m^2I_m)^{-1/2}B_\infty^m$.
\end{corollary}
\begin{proof}
Apply the displayed invertible map to both bodies
in Theorem~\ref{main:separation}.
\end{proof}

The mechanism is a difference between sections and quotients.
Every signed sum of the selected columns stays in
$E=\ran U$, and its norm is determined by $B_\infty^m\cap E$.
A lattice with short independent generators in $C_e$ can have
arbitrarily fine directions transverse to $E$. In the limit,
covering reduces to quotient norms. The next theorem identifies
all quotient limits, including the possible loss of dimension.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \begin{scope}[xshift=-3.15cm]
  \node[font=\small\bfseries,text=Ink] at (0,1.95)
    {Signing remains in the section};
  \fill[Amber!13] (-2.35,-1.25)--(-1.95,-1.25)
    --(2.35,1.25)--(1.95,1.25)--cycle;
  \draw[Amber,thick] (-2.35,-1.25)--(-1.95,-1.25)
    --(2.35,1.25)--(1.95,1.25)--cycle;
  \fill[Blue!12] (0,0) ellipse[x radius=2.15cm,y radius=.14cm];
  \draw[Blue,thick] (0,0) ellipse[x radius=2.15cm,y radius=.14cm];
  \draw[->,Ink] (-2.55,0)--(2.60,0) node[right] {$E$};
  \draw[Coral,line width=3pt] (-.20,0)--(.20,0);
  \fill[Teal] (-1.65,0) circle(2.3pt);
  \fill[Teal] (1.65,0) circle(2.3pt);
  \node[text=Amber] at (-1.45,-1.22) {$K$};
  \node[text=Blue,anchor=south] at (1.25,.17) {$C_e$};
  \node[text=Coral,anchor=north,align=center] at (0,-.40)
    {$K\cap E$};
  \node[text=Teal,align=center] at (0,-1.65)
    {$\displaystyle\sum_i\varepsilon_i u_i\in E$};
 \end{scope}
 \begin{scope}[xshift=3.15cm]
  \node[font=\small\bfseries,text=Ink] at (0,1.95)
    {Covering can move along fibers};
  \fill[Amber!13] (-2.35,-1.25)--(-1.95,-1.25)
    --(2.35,1.25)--(1.95,1.25)--cycle;
  \draw[Amber,thick] (-2.35,-1.25)--(-1.95,-1.25)
    --(2.35,1.25)--(1.95,1.25)--cycle;
  \draw[->,Ink] (-2.55,0)--(2.6,0) node[right] {$\R^r$};
  \draw[Teal,line width=2.3pt] (-2.35,-.25)--(2.35,-.25);
  \node[text=Teal,anchor=north] at (0,-.35) {$\pi K$};
  \draw[dashed,Blue] (1.65,-1.3)--(1.65,1.4);
  \foreach \y in {-.95,-.75,-.55,-.35,-.15,.05,.25,.45,.65,.85,1.05,1.25}
    \fill[Blue] (1.65,\y) circle(.8pt);
  \fill[Teal] (1.65,0) circle(2.3pt);
  \draw[->,thick,Teal] (1.65,.1)--(1.65,.93);
  \node[anchor=east,text=Blue,align=right] at (1.45,1.25)
    {kernel lattice\\becomes dense};
  \node[align=center,text=Ink] at (0,-1.65)
    {$\mu(\Lambda_j,K)\longrightarrow
       \mu(\mathbb Z^r,\pi K)$};
 \end{scope}
 \node[draw=Ink!25,fill=Pale,rounded corners,inner sep=7pt,
       align=center] at (0,-2.65)
 {$\pi_j B_j=M\in\mathbb Z^{r\times n}$ is fixed along a subsequence,
   \quad $\pi B_0=M$\\[2pt]
  $\rank M=r$ forces $\pi E=\R^r$ and $r\le\dim E$.};
\end{tikzpicture}
\caption{The section and quotient mechanism. The two-dimensional
panels are schematic; the counterexamples use the sign-row
construction in Figure~\ref{fig:sign-rows}. In the degeneration proof,
the bounded primitive part of the dual lattice gives the map $\pi$.
The fixed integral matrix at the bottom prevents an additional
quotient direction from surviving outside the limiting source.}
\label{fig:section-quotient}
\end{figure}

\begin{maintheorem}[Degeneration of the source]\label{thm:degeneration}
Let $E\subset\R^n$ have dimension $k\ge1$, let $C_0\subset E$
be a symmetric convex body relative to $E$, and let $K\subset\R^n$
be a full-dimensional symmetric convex body. Suppose the
full-dimensional symmetric bodies $C_\epsilon$ contain $C_0$
and converge to it in Hausdorff distance as $\epsilon\downarrow0$.
Then
\begin{equation}\label{eq:degeneration}
 \lim_{\epsilon\downarrow0}\alpha(C_\epsilon,K)
 =\sup_{\substack{1\le r\le k\\
       \pi:\R^n\twoheadrightarrow\R^r\\
       \pi E=\R^r}}
          \alpha(\pi C_0,\pi K).
\end{equation}
Monotonicity of the family $C_\epsilon$ is not required.
\end{maintheorem}

Sections~\ref{sec:degeneration} and~\ref{sec:gaussian} prove the
two structural results behind the example. Section~\ref{sec:explicit}
provides the uniform positive thickness in
\eqref{eq:specified-thickness}. Section~\ref{sec:family} completes
the construction and gives its crosspolytope form.

\section{Source degeneration and primitive dual quotients}
\label{sec:degeneration}

We use Euclidean norms for the lattice compactness arguments.
The required transference estimate is
\begin{equation}\label{eq:transference}
 \mu(L,B_2^d)\lambda_1(L^*,B_2^d)\le d/2
\end{equation}
for a full lattice in a $d$-dimensional Euclidean space.
This is Banaszczyk's transference theorem~\cite{Ban93};
see also~\cite[Sections~1--2]{ASD19} for the proof and its stronger
asymptotic form. Only a finite constant depending on $d$ is
needed in this section.

\begin{lemma}[A bounded lattice basis]\label{lem:bounded-basis}
If a rank-$r$ Euclidean lattice contains $r$ independent vectors
of length at most $B$, it has a basis whose vectors have length
at most $rB$. If its shortest-vector length is at least $a>0$,
the determinant of every lattice basis, measured in its span,
is at least the volume of the $r$-ball of radius $a/2$.
\end{lemma}
\begin{proof}\label{proof:bounded-basis}
Induct on $r$. A shortest nonzero vector $b_1$ is primitive and
has length at most $B$. Orthogonal projection onto $b_1^\perp$
gives a rank-$(r-1)$ lattice containing $r-1$ independent
vectors of length at most $B$. Choose a projected basis of
lengths at most $(r-1)B$ by induction. Lift its vectors to the
original lattice and subtract integer multiples of $b_1$ so
that each component along $b_1$ has length at most $B/2$.
These lifts and $b_1$ form a basis, with lengths at most $rB$.
The determinant bound follows because open balls of radius
$a/2$ about lattice points are disjoint.
\end{proof}

\begin{lemma}[Primitive coordinates and covering]\label{lem:primitive}
Let $\Lambda\subset\R^n$ be a full lattice, let
$\Gamma=\Lambda^*$, and let $H$ be a subspace spanned by lattice
vectors of $\Gamma$. Choose a basis $\gamma_1,\ldots,\gamma_r$
of $\Gamma\cap H$, and put
\[
 \pi x=(\langle\gamma_1,x\rangle,\ldots,\langle\gamma_r,x\rangle),
 \qquad F=\ker\pi.
\]
Then
\begin{equation}\label{eq:primitive}
 \pi\Lambda=\mathbb Z^r,\qquad
 L=\Lambda\cap F\text{ is a full lattice in }F,\qquad
 L^*=P_F\Gamma.
\end{equation}
If $\rho B_2^n\subset K$ and $\delta=\mu(L,B_2^F)$, then
\begin{equation}\label{eq:fiber-cover}
 \mu(\mathbb Z^r,\pi K)\le\mu(\Lambda,K)
 \le\mu(\mathbb Z^r,\pi K)+\delta/\rho.
\end{equation}
For $F=\{0\}$, set $\delta=0$.
\end{lemma}
\begin{proof}\label{proof:primitive}
The sublattice $\Gamma\cap H$ is primitive: if a positive
integer multiple of $\gamma\in\Gamma$ lies in $H$, then
$\gamma\in H$. Its basis therefore extends to a basis of
$\Gamma$. Taking the dual basis proves all identities in
\eqref{eq:primitive}, including the dual identity within $F$.

Projecting a covering proves the first inequality in
\eqref{eq:fiber-cover}. For the second, take $x\in\R^n$ and
write $q=\mu(\mathbb Z^r,\pi K)$. Choose $z\in\mathbb Z^r$
and $y\in qK$ such that $\pi(x-y)=z$. Choose
$\lambda_0\in\Lambda$ with $\pi\lambda_0=z$.
Now $x-y-\lambda_0\in F$, so it lies within $\delta B_2^F$
of an element of $L$. As $\delta B_2^F\subset(\delta/\rho)K$,
this proves the second inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degeneration}]
\label{proof:degeneration}
We first prove the upper bound. Choose a sequence
$\epsilon_j\downarrow0$ realizing the upper limit, and choose
admissible lattices within $1/j$ of the corresponding suprema.
Replace each by the sublattice generated by $n$ independent
vectors in $C_{\epsilon_j}$. Covering radius increases and
admissibility is preserved. We may write
\begin{equation}\label{eq:bounded-primal}
 \Lambda_j=B_j\mathbb Z^n,\qquad B_je_i\in C_{\epsilon_j}.
\end{equation}
The columns are uniformly bounded by some $R$.
After taking a subsequence, $B_j\to B_0$, and all columns of
$B_0$ lie in $C_0\subset E$.

Put $\Gamma_j=\Lambda_j^*=B_j^{-\top}\mathbb Z^n$.
Every nonzero $\gamma\in\Gamma_j$ has a nonzero integral
inner product with some column of $B_j$, so
\begin{equation}\label{eq:dual-lower}
 \|\gamma\|_2\ge1/R.
\end{equation}
Pass to a subsequence on which each Euclidean successive
minimum of $\Gamma_j$ converges in $[1/R,+\infty]$.
Let $r$ be the number of finite limits. If $r=0$,
\eqref{eq:transference} gives
$\mu(\Lambda_j,B_2^n)\to0$, and hence
$\mu(\Lambda_j,K)\to0$.

Suppose $r\ge1$. Choose $r$ independent bounded vectors of
$\Gamma_j$ and let $H_j$ be their span.
Lemma~\ref{lem:bounded-basis} gives a bounded basis
$\gamma_{j,1},\ldots,\gamma_{j,r}$ of
$\Delta_j=\Gamma_j\cap H_j$.
The determinant lower bound from \eqref{eq:dual-lower}
allows a subsequence with
\[
 \gamma_{j,\ell}\longrightarrow\gamma_\ell,\qquad
 \gamma_1,\ldots,\gamma_r\text{ independent}.
\]
Every vector of $\Gamma_j\setminus H_j$ has norm tending
uniformly to infinity. Otherwise it and the bounded basis
of $\Delta_j$ would contradict
$\lambda_{r+1}(\Gamma_j)\to\infty$.

Let $\pi_j$ and $\pi$ have rows
$\gamma_{j,\ell}^\top$ and $\gamma_\ell^\top$, respectively.
By Lemma~\ref{lem:primitive},
$\pi_j\Lambda_j=\mathbb Z^r$.
The integral matrices $\pi_jB_j$ are bounded, so along a
further subsequence they equal one fixed matrix
$M\in\mathbb Z^{r\times n}$. Invertibility of $B_j$ gives
\begin{equation}\label{eq:fixed-integer}
 \rank M=r,\qquad \pi B_0=M.
\end{equation}
Since all columns of $B_0$ belong to $E$, this proves
\begin{equation}\label{eq:rank-survives}
 \pi E=\R^r,\qquad r\le k.
\end{equation}
It also proves
\begin{equation}\label{eq:limit-minimum}
 \lambda_r(\mathbb Z^r,\pi C_0)\le1.
\end{equation}
The fixed integral matrix is essential: convergence of the
source generators alone would not control the quotient rank.

Put $F_j=H_j^\perp$ and $L_j=\Lambda_j\cap F_j$.
Its dual is $P_{F_j}\Gamma_j$.
For any nonzero $q\in P_{F_j}\Gamma_j$, choose a preimage in
$\Gamma_j$ and reduce its $H_j$-component modulo the bounded
basis of $\Delta_j$. This produces a vector outside $H_j$
with projected component $q$ and uniformly bounded
$H_j$-component. Therefore
\[
 \lambda_1(L_j^*,B_2^{F_j})\longrightarrow\infty,
 \qquad
 \delta_j:=\mu(L_j,B_2^{F_j})\longrightarrow0
\]
by \eqref{eq:transference}. If $r=n$, set $\delta_j=0$.

Choose $\rho>0$ with $\rho B_2^n\subset K$.
Lemma~\ref{lem:primitive} yields
\[
 \mu(\mathbb Z^r,\pi_jK)\le\mu(\Lambda_j,K)
 \le\mu(\mathbb Z^r,\pi_jK)+\delta_j/\rho.
\]
As $\pi_j\to\pi$ and $\pi$ is surjective, the bodies $\pi_jK$
converge in Hausdorff distance to the full-dimensional body
$\pi K$. Hence, for some $\eta_j\to0$,
\[
 (1-\eta_j)\pi K\subset\pi_jK\subset(1+\eta_j)\pi K.
\]
Monotonicity and homogeneity of covering radius give
\[
 \lim_j\mu(\Lambda_j,K)=\mu(\mathbb Z^r,\pi K)
 \le\alpha(\pi C_0,\pi K)
\]
by \eqref{eq:limit-minimum}. This proves the upper bound.

For the lower bound, fix a quotient in
\eqref{eq:degeneration} and an admissible lattice in $\R^r$.
Replace it by the sublattice generated by $r$ independent
vectors in $\pi C_0$. Lift those basis vectors to
$c_1,\ldots,c_r\in C_0$, and append a sufficiently small
basis of $\ker\pi$ lying in $C_\epsilon$.
The resulting lattice $\Lambda_\epsilon$ is admissible
for $C_\epsilon$, and its quotient is the chosen sublattice.
Thus
\[
 \alpha(C_\epsilon,K)\ge\mu(\Lambda_\epsilon,K)
 \ge\mu(\pi\Lambda_\epsilon,\pi K).
\]
Taking the two suprema proves the required lower bound
for every $\epsilon>0$.
\end{proof}

\section{A Gaussian estimate for quotient zonotopes}
\label{sec:gaussian}

The quotient targets in the counterexample have a useful
factorization through a cube. Its first-chaos consequence
is the analytic input to the separation.

\begin{theorem}[Hilbert right inverse through a cube]
\label{thm:gaussian-quotient}
Suppose
\[
 W:\R^N\twoheadrightarrow\R^r,\qquad
 V:\R^r\to\R^N,\qquad
 WV=I_r,\qquad \|V\|_{2\to\infty}\le1.
\]
For $Z=WB_\infty^N$ and $g\sim N(0,I_r)$,
\begin{equation}\label{eq:gaussian-quotient}
 \left(\E\|g\|_Z^2\right)^{1/2}
 \le\sqrt{\pi/2}\,K_G(Z)
 \le C\sqrt{1+\log r}.
\end{equation}
Consequently,
\begin{equation}\label{eq:quotient-alpha}
 \alpha(B_2^r,Z)\le C\sqrt{1+\log r}.
\end{equation}
All constants are independent of $N,W,V$.
\end{theorem}

Here $K_G(X)$ is the supremum over all finite Gaussian spaces
of the norm of the first-chaos projection on $L_2(X)$.
For independent standard Gaussian variables
$g_1,\ldots,g_q$, that projection is
\[
 P_qf=\sum_{\ell=1}^qg_\ell\,\E[g_\ell f].
\]
The Rademacher projection constant $K_R(X)$ is defined
in the same way using independent signs. We require the following
classical dimension estimate.

\begin{lemma}[Finite-dimensional $L_1$ subspaces]\label{lem:k-convex}
If $F$ is an $r$-dimensional subspace of a real $L_1$ space,
then
\[
 K_R(F)\le C\sqrt{1+\log r}.
\]
For every finite-dimensional real normed space $X$,
\[
 K_G(X)\le K_R(X),\qquad K_G(X)=K_G(X^*).
\]
\end{lemma}
\begin{proof}
The first assertion is the standard estimate recorded
explicitly in~\cite[p.~153]{Szarek91}, where it is deduced
from~\cite{Pisier81}.

We recall the short Gaussian comparison argument.
For bounded continuous $X$-valued $f$ on $\R^q$, replace each
$g_j$ by
$g_{j,M}=M^{-1/2}\sum_{\ell=1}^M\varepsilon_{j,\ell}$,
with all signs independent, and put $f_M=f(g_M)$.
Symmetry within each block gives
\[
 R_{qM}f_M
   =\sum_{j=1}^qg_{j,M}\,\E[g_{j,M}f(g_M)].
\]
The central limit theorem and uniform integrability pass
the $K_R(X)$ bound to $P_qf$.
The second moments on the right converge because the
block sums have uniformly bounded fourth moments.
Density of bounded continuous functions in Gaussian $L_2(X)$
proves $K_G(X)\le K_R(X)$.
Finally, scalar first-chaos projection is self-adjoint.
Finite-dimensional duality for $L_2(X)$ therefore gives
the equality of the Gaussian constants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-quotient}]
\label{proof:gaussian-quotient}
Write $v_i$ for row $i$ of $V$, so $\|v_i\|_2\le1$.
Let $h_1,\ldots,h_N$ be independent standard Gaussian
variables, independent of $g$, and define
\begin{equation}\label{eq:bounded-gaussian-lift}
 f_i(g,h)=\sgn\left(
       \langle v_i,g\rangle+
       \sqrt{1-\|v_i\|_2^2}\,h_i\right).
\end{equation}
Since $f(g,h)\in\{-1,1\}^N$ almost surely,
$Wf(g,h)\in Z$, and $\|Wf\|_{L_2(Z)}\le1$.
The scalar inside the sign in \eqref{eq:bounded-gaussian-lift}
is standard Gaussian with covariance $v_{i,\ell}$ with $g_\ell$.
Gaussian regression gives
\[
 \E[g_\ell f_i]=\sqrt{2/\pi}\,v_{i,\ell}.
\]
Projecting onto the span of the $g$ coordinates therefore yields
\begin{equation}\label{eq:first-chaos-identity}
 P_g(Wf)=\sqrt{2/\pi}\,WVg=\sqrt{2/\pi}\,g.
\end{equation}
The norm of $P_g$ is at most $K_G(Z)$: apply the full
first-chaos projection and then condition on $g$.
This proves the first inequality in \eqref{eq:gaussian-quotient}.

The dual of the space with unit ball $WB_\infty^N$ is
isometric to the $r$-dimensional subspace
$W^\top\R^r\subset\ell_1^N$, with norm
$y\mapsto\|W^\top y\|_1$.
Lemma~\ref{lem:k-convex} proves the second inequality.

Let $L=(\E\|g\|_Z^2)^{1/2}$.
Markov's inequality gives Gaussian mass at least $1/2$
to $2LZ$. Banaszczyk's Gaussian vector-balancing
theorem~\cite{Ban98} then gives
$\vb(B_2^r,Z)\le10L$.
Use \eqref{eq:classical} to obtain \eqref{eq:quotient-alpha}.
\end{proof}

\subsection{An elementary alternative}

The logarithmic estimate gives the stronger separation.
The unboundedness itself also follows from the following
direct bound, whose proof uses only Gaussian noise and
John's ellipsoid theorem.

\begin{proposition}\label{prop:elementary-chaos}
Every real $r$-dimensional normed space $X$ satisfies
\begin{equation}\label{eq:elementary-chaos}
 K_G(X)\le2r^{1/6}.
\end{equation}
Consequently, under the hypotheses of
Theorem~\ref{thm:gaussian-quotient},
$\alpha(B_2^r,Z)\le C r^{1/6}$ without using
the first assertion of Lemma~\ref{lem:k-convex}.
\end{proposition}
\begin{proof}\label{proof:elementary-chaos}
Let $P$ be first-chaos projection on a finite Gaussian space.
For $0<t<1$, the noise operators
\[
 (T_{\pm t}f)(g)=
      \E_h f(\pm tg+\sqrt{1-t^2}h)
\]
are contractions on $L_2(X)$ by Jensen's inequality and
Gaussian invariance. Thus
\[
 A_t=\frac{T_t-T_{-t}}{2t}
 \quad\text{has norm at most }t^{-1}.
\]
On Hermite chaos of degree $d$, $A_t$ acts as zero for even
$d$, as one for $d=1$, and as $t^{d-1}$ for odd $d\ge3$.
It follows that $\|P-A_t\|\le t^2$ on Hilbert-valued Gaussian
$L_2$. Choose a Hilbert norm on $X$ with distortion at most
$\sqrt r$ by John's theorem. The same equivalence on $L_2$
gives
\[
 \|P\|_{L_2(X)\to L_2(X)}
 \le t^{-1}+\sqrt r\,t^2.
\]
With $t=(2\sqrt r)^{-1/3}$, the right-hand side is
$(2^{1/3}+2^{-2/3})r^{1/6}<2r^{1/6}$.
The bound is independent of the number of Gaussian coordinates.
The final assertion follows from
\eqref{eq:first-chaos-identity} and the Gaussian
vector-balancing theorem, as above.
\end{proof}

\section{A uniform positive thickness}\label{sec:explicit}

The degeneration theorem explains the geometry. The next
estimate makes the counterexample explicit at positive thickness,
uniformly over all matrices with the stated row bound.

\begin{proposition}[Specified thickness]\label{prop:thickness}
Let $U:\R^k\to\R^m$ have rank $k<m$, and suppose that every
row has Euclidean norm at most one. Let $T_m,B_m,e_m$ be
as in \eqref{eq:specified-thickness}. Suppose $Q_k\ge1/2$
is a common upper bound for
\[
 \alpha(B_2^r,WB_\infty^m),\qquad
 1\le r\le k,\quad WV=I_r,\quad\|V\|_{2\to\infty}\le1.
\]
Then, for $0<e\le e_m$,
\begin{equation}\label{eq:thickness-bound}
 \alpha\big((UU^\top+e^2I_m)^{1/2}B_2^m,B_\infty^m\big)
 \le\frac54Q_k+\frac1{4m}.
\end{equation}
\end{proposition}
\begin{proof}\label{proof:thickness}
Write $T=T_m$ and $B=B_m$. Replace any admissible lattice
by one generated by independent vectors
$b_1,\ldots,b_m\in C_e$. Write $A$ for its basis matrix,
and $\Gamma=A^{-\top}\mathbb Z^m$ for its dual.
The identity
$C_e=[\,U\ \ eI_m\,]B_2^{k+m}$ gives
\begin{equation}\label{eq:column-split}
 b_i=Uz_i+ew_i,\qquad
 \|z_i\|_2^2+\|w_i\|_2^2\le1.
\end{equation}
In particular $\|b_i\|_2\le\sqrt m+1\le2m$.

\smallskip\noindent
\emph{A gap among dual minima.}
There cannot be $k+1$ independent dual vectors of length
at most $T^{k+1}$. To see this, put $p=k+1\le m$,
let $G$ have these vectors as columns, and select $p$
columns $A_J$ for which the integral square matrix
$M=G^\top A_J$ is invertible.
Then $|\det M|\ge1$, whereas
\[
 M=G^\top UZ_J+eG^\top W_J
\]
has a first term of rank at most $p-1$.
For $L=T^{k+1}\le T^m$,
\[
 \|M\|_{\op}\le2m^2L,\qquad s_p(M)\le emL.
\]
Consequently
\begin{equation}\label{eq:integer-rank-obstruction}
 |\det M|
 \le e(2m^2L)^p
 \le e(2m^2T^m)^m
 \le B^{-2}<1,
\end{equation}
a contradiction.

There are $k+1$ intervals $(T^j,T^{j+1}]$ for $0\le j\le k$
and at most $k$ successive minima in their union.
Choose an empty interval, and let $r$ count the successive
minima at most $T^j$. Then $0\le r\le k$ and
\begin{equation}\label{eq:minima-gap}
 \lambda_r(\Gamma)\le T^j,\qquad
 \lambda_{r+1}(\Gamma)>T^{j+1}.
\end{equation}
If $r=0$, transference gives
\[
 \mu(A\mathbb Z^m,B_\infty^m)
 \le\mu(A\mathbb Z^m,B_2^m)
 \le\frac{m}{2T^{j+1}}\le\frac1{8m},
\]
which is sufficient.

\smallskip\noindent
\emph{The quotient and its kernel.}
Suppose $r\ge1$ and put $L=T^j$.
Choose $r$ independent dual vectors of length at most $L$,
let $H$ be their span, and use
Lemma~\ref{lem:bounded-basis} to choose a basis
$\gamma_1,\ldots,\gamma_r$ of $\Gamma\cap H$
with lengths at most $rL\le mL$.
Set
\[
 \pi x=(\langle\gamma_1,x\rangle,\ldots,
              \langle\gamma_r,x\rangle),\qquad
 F=\ker\pi,\qquad L_0=A\mathbb Z^m\cap F.
\]
Lemma~\ref{lem:primitive} gives
$\pi A\mathbb Z^m=\mathbb Z^r$ and
$L_0^*=P_F\Gamma$.
Reduce the $H$-component of a preimage of a nonzero vector
of $P_F\Gamma$ modulo the displayed basis.
Its reduced component has norm at most $m^2L/2$,
while every full preimage outside $H$ has norm greater
than $TL$ by \eqref{eq:minima-gap}.
Since $T=4m^2$,
\begin{equation}\label{eq:explicit-kernel}
 \lambda_1(L_0^*)\ge TL/2,\qquad
 \mu(L_0,B_2^F)\le\frac{m}{TL}\le\frac1{4m}.
\end{equation}

\smallskip\noindent
\emph{Control of the projected source.}
The integral matrix $\pi A$ has rank $r$.
Choose $r$ columns for which $M=\pi A_J$ is invertible.
As $\|\pi\|_{\op}\le m^{3/2}L$ and
$\|A_J\|_{\op}\le2m\sqrt m$, putting $D=2m^3$ gives
\begin{equation}\label{eq:minor-singular}
 \|M\|_{\op}\le DL,\qquad
 s_r(M)\ge(DL)^{-(r-1)}.
\end{equation}
The second inequality uses $|\det M|\ge1$.
On the other hand,
\[
 M=(\pi U)Z_J+e\pi W_J,\qquad
 \|e\pi W_J\|_{\op}\le em^2L.
\]
The chosen thickness satisfies
\begin{equation}\label{eq:noise-small}
 2em^2D^{r-1}L^r
 \le eB^m\le B^{-2}\le\tfrac14.
\end{equation}
For the first inequality, use $r\le k<m$, $j\le k$,
$L=T^j$, and $B=4DT^m$.
It follows from \eqref{eq:minor-singular} that
$(\pi U)Z_J$ has smallest singular value at least
$\tfrac12(DL)^{-(r-1)}$.
Since $\|Z_J\|_{\op}\le\sqrt r\le\sqrt m$,
$H_0=\pi U$ has rank $r$ and
\[
 s_r(H_0)\ge\frac1{2\sqrt m}(DL)^{-(r-1)}.
\]
Thus
\begin{equation}\label{eq:whitened-noise}
 e\|(H_0H_0^\top)^{-1/2}\pi\|_{\op}
 \le2em^2D^{r-1}L^r\le\tfrac14.
\end{equation}
Apply \eqref{eq:column-split} to each column of $A$.
In the norm with unit ball $\pi UB_2^k$, its projected
column has norm at most $1+1/4=5/4$.
These integral projected columns span, so
\begin{equation}\label{eq:projected-minimum}
 \lambda_r(\mathbb Z^r,\pi UB_2^k)\le5/4.
\end{equation}

\smallskip\noindent
\emph{Finish the covering estimate.}
Put
\[
 W=(H_0H_0^\top)^{-1/2}\pi,\qquad
 V=UH_0^\top(H_0H_0^\top)^{-1/2}.
\]
Then $WV=I_r$. The map
$H_0^\top(H_0H_0^\top)^{-1/2}$ is an isometric embedding
into $\R^k$, so the rows of $V$ have norm at most one.
The quotient bound and \eqref{eq:projected-minimum} give
\[
 \mu(\mathbb Z^r,\pi B_\infty^m)\le\tfrac54Q_k.
\]
Finally, apply \eqref{eq:fiber-cover} with
$B_2^m\subset B_\infty^m$ and use
\eqref{eq:explicit-kernel}. Taking the supremum over
admissible lattices proves \eqref{eq:thickness-bound}.
\end{proof}

\section{The sign-row construction and its consequences}
\label{sec:family}

The construction uses all sign patterns in its rows, with one
representative from each antipodal pair. This makes the signing
lower bound an identity.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\small,x=1cm,y=1cm]
 \node[font=\bfseries,text=Ink] at (-3.4,3.0)
   {One row follows every signing};
 \node[anchor=west] at (-6.0,1.35)
 {$\displaystyle
  U=\frac1{\sqrt3}
  \begin{pmatrix}
  1&1&1\\
  \color{Teal}1&\color{Teal}1&\color{Teal}-1\\
  1&-1&1\\
  1&-1&-1
  \end{pmatrix},
  \qquad
  \eta=\begin{pmatrix}1\\1\\-1\end{pmatrix}$};
 \node[draw=Teal,fill=Teal!7,rounded corners,inner sep=6pt,
       align=center] at (-3.4,-1.50)
 {$\displaystyle U\eta=\frac1{\sqrt3}
      \begin{pmatrix}1\\\color{Teal}3\\-1\\1\end{pmatrix}$};
 \begin{scope}[xshift=3.4cm,yshift=.45cm,x=.52cm,y=.52cm]
  \draw[->,Ink] (-1.7,0)--(3.7,0)
    node[right] {$\sigma\cdot\eta$};
  \foreach \x in {-1,0,1,2,3}
    \draw[Ink] (\x,-.10)--(\x,.10);
  \node[anchor=north] at (-1,-.15) {$-1$};
  \node[anchor=north] at (0,-.15) {$0$};
  \node[anchor=north] at (1,-.15) {$1$};
  \node[anchor=north] at (3,-.15) {$3$};
  \draw[Blue,line width=5pt] (0,2.0)--(1,2.0);
  \draw[Teal,line width=5pt] (0,1.25)--(3,1.25);
  \draw[Blue,line width=5pt] (0,-1.1)--(-1,-1.1);
  \draw[Blue,line width=5pt] (0,-1.85)--(1,-1.85);
  \node[anchor=east] at (-1.9,2.0) {$(1,1,1)$};
  \node[anchor=east,text=Teal] at (-1.9,1.25) {$(1,1,-1)$};
  \node[anchor=east] at (-1.9,-1.1) {$(1,-1,1)$};
  \node[anchor=east] at (-1.9,-1.85) {$(1,-1,-1)$};
  \node[font=\bfseries,text=Ink] at (.6,4.90)
    {The four inner products};
 \end{scope}
 \node[text=Teal] at (3.4,-1.65)
   {$\displaystyle\|U\eta\|_\infty=\sqrt3$};
 \node[draw=Ink!25,fill=Pale,rounded corners,inner sep=7pt,
       align=center] at (0,-3.50)
 {$m=2^{k-1}$,\quad
  $\mathcal S_k=\{\sigma\in\{-1,1\}^k:\sigma_1=1\}$,\quad
  $U_{\sigma i}=\sigma_i/\sqrt k$\\[3pt]
  $\displaystyle
   \max_{\sigma\in\mathcal S_k}|\langle\sigma,\eta\rangle|
    =k
   \quad\Longrightarrow\quad
   \|U\eta\|_\infty=\sqrt k
   \quad\text{for every }\eta\in\{-1,1\}^k$.};
\end{tikzpicture}
\caption{The signing obstruction for $k=3$ and its general identity.
The row $\eta$ or $-\eta$ belongs to the matrix, so one coordinate
of every signed sum has magnitude $\sqrt k$. The corresponding
source ellipsoid has these columns and a specified small positive
thickness in the orthogonal complement.}
\label{fig:sign-rows}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{main:separation}]
\label{proof:separation}
The rows of $U$ have norm one, and
$U^\top U=(m/k)I_k$, so $U$ has rank $k<m$.
Theorem~\ref{thm:gaussian-quotient} supplies a common bound
$Q_k\le C\sqrt{1+\log k}$ in
Proposition~\ref{prop:thickness}. That proposition proves
the upper bound for $\alpha$ in \eqref{eq:main-gap}.

Each column $Ue_i$ belongs to
$UB_2^k\subset C_e$. For every signing
$\eta\in\{-1,1\}^k$, one of $\eta,-\eta$
belongs to $\mathcal S_k$. Hence
\begin{equation}\label{eq:exact-signing}
 \|U\eta\|_\infty
 =\frac1{\sqrt k}
     \max_{\sigma\in\mathcal S_k}|\langle\sigma,\eta\rangle|
 =\sqrt k.
\end{equation}
This proves the lower bound.
\end{proof}

The limiting interpretation is also explicit. Let $C_0=UB_2^k$.
For a quotient $\pi$ with $\pi(\ran U)=\R^r$, put $H_0=\pi U$.
The invertible map $(H_0H_0^\top)^{-1/2}$ sends
$\pi C_0$ to $B_2^r$ and $\pi B_\infty^m$ to $WB_\infty^m$,
where
\[
 W=(H_0H_0^\top)^{-1/2}\pi,\qquad
 V=UH_0^\top(H_0H_0^\top)^{-1/2}.
\]
Again $WV=I_r$ and all rows of $V$ have norm at most one.
Theorem~\ref{thm:degeneration} and the Gaussian quotient estimate
therefore give the same asymptotic upper bound.
Proposition~\ref{prop:thickness} makes this argument uniform
at the stated positive value of $e$.

\begin{corollary}[Crosspolytope source and a fixed input]
\label{cor:crosspolytope}
For every $k\ge3$, there is an explicit centrally symmetric
parallelepiped $P\subset\R^m$, $m=2^{k-1}$, such that
\begin{equation}\label{eq:crosspolytope-gap}
 \min_{\varepsilon\in\{-1,1\}^m}\|\varepsilon\|_P
 \ge\frac{\sqrt k}{2},
 \qquad
 \alpha(B_1^m,P)\le A_0\sqrt{1+\log k}.
\end{equation}
Thus the standard basis input in $B_1^m$ itself witnesses
an unbounded gap.
\end{corollary}
\begin{proof}\label{proof:crosspolytope}
Let $E=\ran U$, and choose an orthonormal basis
$Q:\R^{m-k}\to E^\perp$. Take $e=e_m$ and
\[
 0<\delta\le\min\left\{e,\frac{\sqrt k}{2\sqrt m}\right\},
 \qquad A=[\,U\ \ \delta Q\,].
\]
The matrix $A$ is invertible. Its first $k$ columns lie in
$UB_2^k\subset C_e$, and its remaining columns lie in
$eB_2^m\subset C_e$. Thus $D=AB_1^m\subset C_e$ and
$\alpha(D,B_\infty^m)\le\alpha(C_e,B_\infty^m)$.
For every signing $(\eta,\tau)$ of its columns,
\[
 \|U\eta+\delta Q\tau\|_\infty
 \ge\sqrt k-\delta\|Q\tau\|_2
 =\sqrt k-\delta\sqrt{m-k}\ge\frac{\sqrt k}{2}.
\]
Set $P=A^{-1}B_\infty^m$ and use linear invariance.
All choices can be specified by taking $\delta$ equal to
the displayed minimum and obtaining $Q$ by Gram--Schmidt
from the first linearly independent projected coordinate vectors.
\end{proof}

\begin{corollary}[Separation without the logarithmic estimate]
\label{cor:elementary-gap}
The same explicit ellipsoids and parallelepipeds satisfy
$\alpha\le C k^{1/6}$ using only
Proposition~\ref{prop:elementary-chaos} in place of the
$L_1$-subspace estimate. Consequently
$\vb/\alpha\ge c k^{1/3}$ follows independently of that estimate.
\end{corollary}
\begin{proof}
Use $Q_k\le Ck^{1/6}$ in
Proposition~\ref{prop:thickness}, and retain the signing
lower bounds already proved.
\end{proof}

\section{Source reduction and a remaining comparison}
\label{sec:question}

The crosspolytope form is also natural from an exact
source-reduction identity.

\begin{proposition}\label{prop:source-reduction}
For full-dimensional symmetric bodies $C,K\subset\R^n$,
\begin{align}
 \alpha(C,K)
 &=\sup_{\substack{A\in GL_n(\R)\\Ae_i\in C}}
       \alpha(AB_1^n,K),\label{eq:alpha-reduction}\\
 \beta_n(C,K)
 &=\sup_{\substack{A\in GL_n(\R)\\Ae_i\in C}}
       \beta_n(AB_1^n,K).\label{eq:beta-reduction}
\end{align}
\end{proposition}
\begin{proof}\label{proof:source-reduction}
The inclusions $AB_1^n\subset C$ prove one direction
in both identities. For \eqref{eq:alpha-reduction}, take
an admissible lattice, choose $n$ independent vectors in
$C$, and let $A$ have these columns. Replacing the lattice
by $A\mathbb Z^n$ increases its covering radius, and this
sublattice is admissible for $AB_1^n$.

For \eqref{eq:beta-reduction}, every independent $n$-input
is contained in its own crosspolytope. A dependent input
can be approximated by independent inputs in $C$: shrink
its columns slightly toward zero, then perturb them
inside the interior of $C$. The minimum over the finite
set of signings is continuous in the columns.
\end{proof}

A prospective covering invariant must retain the section
information lost in Theorem~\ref{thm:degeneration}.
For the following question, use the local notation
\begin{equation}\label{eq:section-supremum}
 \alpha_{\rm sec}(C,K)
   =\sup_{\{0\}\ne E\subset\R^n}
         \alpha_E(C\cap E,K\cap E),
\end{equation}
where $E$ ranges over linear subspaces and $\alpha_E$
uses full lattices in $E$ and its last successive minimum
$\lambda_{\dim E}$. The classical comparison in each
subspace gives
\begin{equation}\label{eq:section-forward}
 \alpha_{\rm sec}(C,K)\le\vb(C,K).
\end{equation}
Indeed, all inputs in $C\cap E$ are allowed inputs in $C$,
and their signed sums remain in $E$.

This enlargement detects the present obstruction.
For $E=\ran U$, the map $U:\R^k\to E$ satisfies
$\|Ux\|_\infty=\|x\|_1/\sqrt k$.
Thus the source section contains $UB_2^k$, while
$B_\infty^m\cap E=U(\sqrt k B_1^k)$.
The lattice $\mathbb Z^k$ has last minimum one in $B_2^k$
and covering radius $\sqrt k/2$ in $\sqrt k B_1^k$.
Consequently
\[
 \alpha_{\rm sec}(C_e,B_\infty^m)\ge\frac{\sqrt k}{2}.
\]

\begin{question}\label{q:section-reverse}
Is there an absolute constant $A$ such that, for every
$n\ge1$ and every pair of full-dimensional origin-symmetric
convex bodies $C,K\subset\R^n$,
\[
 \vb(C,K)\le A
 \sup_{\{0\}\ne E\subset\R^n}
       \alpha_E(C\cap E,K\cap E)?
\]
\end{question}

The exact degeneration formula explains why the full-space
parameter fails. It does not convert unrestricted lattice
coefficients to sign coefficients after all target sections
are retained. That is the remaining step in the question.

\end{document}